\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[letterpaper,hmargin=1.02in,vmargin=.965in,headheight=15pt]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr,flafter,etoolbox,needspace}
\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vspace*{-13pt}}{}{\PackageError{title}{Could not set title spacing}{}}
\makeatother
\definecolor{ink}{HTML}{28464B}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A common torus permutation basis for a nonreversible quantum double stack},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathcal D}\newcommand{\V}{\mathcal C}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\calA}{\mathcal A}\newcommand{\one}{\mathbf1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A common torus permutation basis\\for a nonreversible quantum double stack}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can the orientation-preserving mapping classes of an unpunctured torus permute one orthonormal basis even when the underlying topological order is inequivalent to its reverse? We prove that they can for a stack of twisted quantum doubles of the nonabelian group of order 55. With two copies of each of two twisted factors, a common permutation basis exists exactly when at least 44 untwisted factors are added. At that threshold an explicit finite set of size \(49^{48}\) realizes the entire torus character. Below it, one modular word would have a negative number of six-cycles. All weighted higher Gauss sums are positive, but a known figure-eight surgery has nonreal partition function. The torus basis is abstract. In a separate real two-branch Hamiltonian, positivity of the transported ground-band mixture would force a distinguishable clustering branch to be fixed by on-site conjugation. If local basis changes preserve the branch orders and conjugation reverses them, this excludes a stoquastic representative whose Gibbs states have that mixture as their local limit. It does not exclude other sign-free simulations.
\end{abstract}

\section{A torus test and its converse}

If the two standard modular matrices permute the same orthonormal basis, then so does every word in them. When only the spectrum of each word is specified, however, a different relabeling can be used for each cyclic subgroup. There is no such freedom for a single permutation action of the whole group. Even nonnegative character values can mislead. For a permutation \(p\), its traces at \(p,p^2,p^3,p^6\) must give a nonnegative integer when combined as
\[
  \tfrac16\bigl(\tr p^6-\tr p^3-\tr p^2+\tr p\bigr).
\]
This counts the six-cycles. For example, with no untwisted layers our test word has traces \(1,625,625,1\) at powers \(1,2,3,6\). All are positive, yet the putative cycle count is \(-208\). The same test still fails at 43 untwisted layers. With 44 layers we will construct an action of the entire group, not just pass this necessary test.

Let \(G=\langle a,b\mid a^{11}=b^5=1,\ bab^{-1}=a^3\rangle\). Write \(\kappa\) for the standard generator of \(H^3(\Z/5,U(1))\), inflated along \(G\to\Z/5\). Let \(\V_u=Z(\mathrm{Vec}_{G}^{\,\kappa^u})\) be the corresponding Mignard--Schauenburg center \cite{ms}. Choose the canonical anomaly-free center normalization. Denote Deligne powers and products by ordinary powers and juxtaposition, respectively. Set
\begin{equation}
   \D_n=\V_1^2\,\V_2^2\,\V_0^n,\qquad n\in\Z_{\ge0}.
   \label{Dn}
\end{equation}
Each factor has rank 49 and total quantum dimension 55. By torus representation we mean the linear action of the orientation-preserving mapping class group \(\SL(\Z)\) in the chosen normalization. A reversed category has opposite braiding and conjugate twists. A unitary category is called reversible here if it is equivalent as a ribbon category to its reverse. This does not assert an anomaly-free microscopic realization of a chosen symmetry.

\begin{theorem}\label{main}
The torus representation of \(\D_n\) admits a single orthonormal permutation basis if and only if \(n\ge44\). For \(n=44\) the representation itself, with no scalar multiplier or additional factors, is obtained by linearizing an explicit finite set of size \(49^{48}\). For every \(n\ge0\), \(\D_n\) is not reversible and all its weighted higher Gauss sums are strictly positive.
\end{theorem}

The test concerns operators on the abstract Hilbert space of an \emph{unpunctured} torus. Neither an anyon labeling, a preferred vacuum vector nor Wilson loop operators have to be preserved by its change of basis. The number 44 is sharp for \eqref{Dn} and is not a universal minimum rank or layer count.

Figure~\ref{fig:threshold} locates the transition for the single six-cycle test. The positive side of the theorem uses the separate character certificate.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/threshold.pdf}
\caption{\textbf{One word rules out all lower layer counts.} Each point shows the six-cycle expression \(c_6(n)\) in \eqref{neg}, divided by the positive factor \(625\,25^n/6\) to preserve its sign across the range. Circles are negative and the diamond at 44 is positive. The zoom uses the same normalization. This sign change alone does not produce a permutation action.}
\label{fig:threshold}
\end{figure}

Smith, Golan and Ringel \cite[Secs.~V--VII]{sgr} derive modular positivity constraints in a setting with explicit physical hypotheses, proving their results for an Abelian class and discussing extensions (the non-Abelian extension in Sec.~VII B assumes the conjectured universal overlap). An entrywise nonnegative unitary matrix has columns of disjoint support and so is a permutation matrix. Their simultaneous condition motivates our choice of test. Mapping-class word diagnostics are also discussed in \cite[Sec.~VII]{gsr}, where the general overlap formula is conjectural. Seo et al.\ \cite{seo} give a higher-Gauss-sum sign criterion. Neither necessary condition is asserted in these results to furnish a general construction of a locally stoquastic Hamiltonian. The MS examples already distinguish a category from its modular data \cite{ms}. The question here is whether a nonreversible example also lies in the \emph{positive integral} image of finite permutation actions. This is a converse question posed here, not a contradiction of the prior necessity results. Gustafson \cite[Thm.~4.5]{gustafson} obtains a permuted finite spanning set for twisted Dijkgraaf--Witten theories; it can contain dependent vectors, so it does not supply the same-dimensional orthonormal point basis required here.

The commuting-pair action and cyclic quadratic modular matrices used below specialize Coste, Gannon and Ruelle \cite[Secs.~3.3, 5.3, 6.1]{cgr}. The proof has three parts. In Section~\ref{torus} the flat connections split the torus space into a cyclic Weil representation and a permutation action on 24 points. Section~\ref{certsec} gives a short certificate for the resulting character. Two elementary permutation sets absorb the exceptional residues of some large rational multiplicities. The remaining coefficients admit a small integer correction, which we print explicitly. In Section~\ref{surg} a partition function independent of this basis detects nonreversibility. Sections~\ref{phase} and \ref{ham} give the separate state-selection argument and its precise physical use.

\section{The character on the complete finite quotient}\label{torus}

Use the finite groups
\[
 A=\SL(\Z/25),\qquad B=\SL(\F_{11}).
\]
Reduction of \(\SL(\Z)\) surjects onto \(A\times B\). Indeed each factor over its local ring is generated by elementary matrices, by unimodular row reduction, and the Chinese remainder theorem chooses an integral lift of each elementary parameter with zero parameter in the other factor. We need no assertion about faithfulness of a particular tensor power.

\begin{lemma}\label{split}
In the center normalization the torus representation of \(\V_u\) is \(V_u=R_u\oplus W\). Here \(W\) is the permutation module of \(B\) on \((\F_{11}^2-\{0\})/\langle3\rangle\), and \(R_0\) permutes \(\F_5^2\) via reduction of \(A\). For \(u=1,2\), let \(z=\exp(2\pi i/25)\). In a cyclic anyon basis indexed by \(x,y\in\Z/25\),
\[
 R_u(S)_{xy}=\tfrac15z^{-2uxy},\qquad
 R_u(T)_{xy}=\delta_{xy}z^{ux^2}.
\]
\end{lemma}

\begin{proof}
Use the flat-bundle description of the finite gauge torus state space as invariant sections of the transgressed cocycle line on commuting pairs \cite{fq,hww}. Write group elements as \((v,i)\in\F_{11}\rtimes\F_5\). For a commuting pair \((v,i),(v',j)\) one has
\[
 (1-3^j)v=(1-3^i)v'.
\]
If \((i,j)\ne(0,0)\), one of the displayed coefficients is invertible. Both coordinates can then be removed by the same translation conjugation in \(\F_{11}\). There is one orbit per such pair, represented in the chosen cyclic section of \(G\). The cocycle lines and all mapping-class and gauge phases on these representatives pull back from the quotient. Stabilizers introduce no additional constraint here. The quotient sector is the twisted cyclic double, for which every commuting pair contributes a line. Adding the identity pair gives exactly the 25 cyclic holonomy lines with their torus action. If \(i=j=0\), the other pairs form the 24 orbits in \(W\). The restrictions of the transgression phases there are trivial, since both holonomies have zero quotient. Change of torus cycles acts on these orbits by the usual linear transformations. This proves a representation splitting rather than equality of spectra.

In the untwisted cyclic theory the holonomy basis is permuted. In the nonzero cyclic twists, unit flux with zero electric label has spin \(z^u\). The simple lines all have dimension one. The twist formula for the cyclic double gives spins \(z^{u k^2+5kt}\) for flux \(k\) and charge \(t\in\F_5\). A pointed metric group of order 25 with a spin of order 25 cannot have exponent five (on an odd abelian group the order of a twist divides the exponent). Thus the unit-flux line generates its group, with quadratic form \(x\mapsto z^{u x^2}\). Fourier transformation of the inverse associated bicharacter and the twist transformation give the displayed kernels. The normalized sum \(5^{-1}\sum_x z^{u x^2}=1\), by writing \(x=i+5j\) and summing in \(j\). The normalized sum gives signature zero modulo eight, so the Weil action is linear. Its level is 25, and the principal congruence subgroup at that level acts trivially by the even-signature case of \cite[Lem.~5.12]{stromberg}.
\end{proof}

Write \(r(g)\) for the number of fixed vectors in \(\F_5^2\) and \(w(h)\) for the number of fixed orbits in \(W\). Put \(\chi_{R_1}(g)=a(g)+b(g)\sqrt5\). Its partner is \(\chi_{R_2}(g)=a(g)-b(g)\sqrt5\). Here and below products of characters on different factors denote exterior tensor products. Consequently
\begin{equation}
 f_n(g,h)=\chi_{\D_n}(g,h)
  =\bigl((w+a)^2-5b^2\bigr)^2(w+r)^n .                \label{f}
\end{equation}
For precision, the finite arithmetic verifying these assertions follows. For \(g=\left(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\right)\in A\) the two Fourier-kernel traces are
\begin{align}
 \chi_{R_u}(g)&=\tfrac15\sum_x z^{u\gamma^{-1}(\alpha+\delta-2)x^2},
       &&5\nmid\gamma, \label{unit}\\
 &=\tfrac1{25}\sum_{x,y}
 z^{u\{\alpha^{-1}\beta x^2-\alpha^{-1}\gamma y^2+
                     2(1-\alpha^{-1})xy\}},
       &&5\mid\gamma. \label{nonunit}
\end{align}
All variables in these sums are modulo 25. For the first formula, write \(N(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\), \(D(v)=\mathrm{diag}(v,v^{-1})\), and \(S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\). Then
\[
 g=N(\alpha/\gamma)\,S\,D(\gamma)\,N(\delta/\gamma).
\]
The diagonal sends \(e_y\) to \(e_{\gamma^{-1}y}\) without a sign because the normalized quadratic sum is 1 for every unit multiple of \(u\) by the same \(i+5j\) computation. Multiplying the four kernels gives exponent \(u\gamma^{-1}(\alpha x^2+\delta y^2-2xy)\) and amplitude \(1/5\). In the second case \(\alpha\) is a unit. Write \(g=S^{-1}(Sg)\) and multiply the two kernels before taking the trace to obtain \eqref{nonunit}. The substitution \(z\mapsto z^2\) exchanges the two traces.

\begin{center}
\begin{tabular}{rrrr}\toprule
\(a\)&\(b^2\)&\(r\)&elements of \(A\)\\\midrule
1&0&1&11875\\
5&0&5&600\\
0&1&5&2400\\
25&0&25&1\\
0&25&25&24\\
5&0&25&60\\
$-5$&0&25&40\\\bottomrule
\end{tabular}
\end{center}
The rows list \emph{profiles}, not individual conjugacy classes. To reproduce them, enumerate determinant-one residue matrices, choose the lexicographically first unseen matrix and conjugate by all matrices to obtain its whole class. Sum the monomials in \eqref{unit} or \eqref{nonunit}, reduce using
\(\Phi_{25}(z)=1+z^5+z^{10}+z^{15}+z^{20}=0\), then divide by the displayed denominator. The reduced coefficients are those of \(a+b(-1-2z^{10}-2z^{15})\), with the expression in parentheses equal to \(\sqrt5\). Count \(r\) by solving \(gx=x\) modulo 5. This calculation gives 49 classes in \(A\). For \(B\) there are 15 classes. Counting nonzero \(x\in\F_{11}^2\) with \(hx=sx\) for \(s\in\langle3\rangle\) and dividing by five gives \(w=0,2,4,24\), on \(935,120,264,1\) elements respectively.

\section{An integral permutation certificate}\label{certsec}

A transitive action of a group \(U\) on \(U/H\) has character
\begin{equation}
 m_H(g)=\frac{\abs{C_U(g)}\,\abs{H\cap[g]}}{\abs H}.          \label{marks}
\end{equation}
Indeed a coset \(xH\) is fixed precisely when \(x^{-1}gx\in H\), and each conjugate in \(H\) is attained by \(\abs{C_U(g)}\) elements \(x\). The matrices below are obtained by \eqref{marks}. Positive integral sums of their columns are actual finite sets. Rational or virtual sums lack this implication, as the distinctions in the Burnside-to-character map illustrate \cite{bartel}.

\subsection{The small coset actions}

Let \(K=\ker(A\to\SL(\F_5))\). Identify \(\F_5^3\) with \(K\) by
\[
 (x,y,z')\longmapsto I+5
 \begin{pmatrix}x&y\\z'&-x\end{pmatrix}.
\]
Use types \(I,N,S,E\) for zero, nonzero nilpotent, split and nonsplit elements, according to whether the discriminant parameter \(x^2+yz'\) is zero, a nonzero square, or a nonsquare. Their sizes are \(1,24,60,40\). The fixed-order subgroup list \(H_0,\ldots,H_7\) and the characters \(\pi_j=m_{H_j}\) are as follows. All these characters vanish outside \(K\).
\begin{center}
{\small\bfseries Coset characters on the kernel types (one action per row)}\par\smallskip
\begin{tabular}{clrrrrr}\toprule
\(j\)&subspace&\(\abs{H_j}\)&\(I\)&\(N\)&\(S\)&\(E\)\\\midrule
0&zero&1&15000&0&0&0\\
1&\(\langle(0,0,1)\rangle\)&5&3000&500&0&0\\
2&\(\langle(0,1,1)\rangle\)&5&3000&0&200&0\\
3&\(\langle(0,1,2)\rangle\)&5&3000&0&0&300\\
4&\(x=0\)&25&600&200&80&120\\
5&\(y=0\)&25&600&100&200&0\\
6&\(z'=x+y\)&25&600&0&120&180\\
7&all&125&120&120&120&120\\\bottomrule
\end{tabular}
\end{center}
Let \(K_0\) be the \(4\times8\) matrix with \(\pi_j\) as columns in this order. These are all eight distinct induced-character columns obtained from the 64 subspaces of \(K\). Their exhaustiveness is not required. Add five cyclic subgroups \(L_i\) generated by
\(\left(\begin{smallmatrix}0&1\\24&2+5i\end{smallmatrix}\right)\), \(0\le i<5\), each of order 25. Write \(\lambda_i=m_{L_i}\). On \(K\), every \(\lambda_i\) has values \(600,100,0,0\). Outside \(K\), each takes value 20 on the conjugates of the generators of its own cyclic subgroup and is zero elsewhere. These five supports are disjoint and together exhaust \(r=5\), as can be checked by the class-intersection formula \eqref{marks}. These types distinguish the five coset columns even though four have the same trace profile in \eqref{f}.

On \(B\) take \(Q_0=\one,\ Q_1=m_{C_{11}},\ Q_2=m_{C_5},\ Q_3=m_{\{1\}},\ Q_4=W\), identifying sets and their characters when harmless. The subgroups of orders 11 and 5 are generated by \(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\) and \(\mathrm{diag}(3,4)\), respectively. Together these generators stabilize the orbit of the first coordinate vector and generate its full stabilizer of order 55. On \(w=0,2,4,24\), the matrix with columns \(Q_h\) is
\begin{equation}
 B_0=\begin{pmatrix}
 1&0&0&0&0\\1&10&0&0&2\\1&0&4&0&4\\1&120&264&1320&24
 \end{pmatrix}.
 \label{bmatrix}
\end{equation}
In particular \(Q_1=5Q_4-5Q_2+Q_3\) as characters. This signed identity allows two different descriptions of one character. It does not allow subtraction of arbitrary sets.

\subsection{Removing the residue outside the kernel}

We first remove \((\{*\}\sqcup W)^{48}\), with character \((1+w)^{48}\). This accounts exactly for every \(g\) with \(r(g)=1\). For \(r(g)=5\) the residue divided by 20, the nonzero value of the relevant \(\lambda_i\), is one of the two functions
\begin{align*}
 t_0(w)&=\bigl((w+5)^{48}-(w+1)^{48}\bigr)/20,\\
 t_i(w)&=\bigl((w^2-5)^2(w+5)^{44}-(w+1)^{48}\bigr)/20
             \quad(1\le i<5).
\end{align*}
Thus \(\sum_i\lambda_it_i\) is the desired residual outside \(K\). Define \(d(F)\) to be the coordinates of a function of \(w\) on the first four columns of \(B_0\). Explicitly, for \((F(0),F(2),F(4),F(24))=(u,s,t,v)\),
\[
 d(F)=\bigl(u,(s-u)/10,(t-u)/4,(v+77u-12s-66t)/1320\bigr).
\]
For each \(i\) set \((x,y,z',v)=5d(t_i)\) and \(\epsilon=y-\lfloor y\rfloor\). By \eqref{bmatrix}, \(5t_i\) has the following coefficient vector on the five columns
\[
 \alpha_i=(x,y-\epsilon,z'-5\epsilon,v+\epsilon,5\epsilon).
\]
Direct substitution at the four \(w\) gives \(\epsilon=2/5\) in each row. Each \(\alpha_i\) is integral and componentwise at least \(p=(1,0,0,1,2)\), with \(\alpha_i\equiv p\bmod5\). Thus
\[
  A_{ih}=(\alpha_{ih}-p_h)/5\in\Z_{\ge0},\qquad
  P=Q_0+Q_3+2Q_4 .
\]
Here \(P\) is an actual set of 1369 points. The apparent fractional character \(P\sum_i\lambda_i/5\) is needed only outside \(K\), where \(\sum_i\lambda_i/5=r-1\). We can use the \emph{actual} set
\((\F_5^2-\{0\})\times P\) instead. This is the residue repair. Inside \(K\) its character is \(24P\), which will be subtracted before handling the remaining four rows.

\subsection{The kernel correction}

For each kernel row \(k=I,N,S,E\), use the triple \((a_k,b_k^2,\ell_k)\) from the table
\[
  (25,0,600),\quad(0,25,100),\quad(5,0,0),\quad(-5,0,0).
\]
Here \(\ell_k\) is the common value of the five \(\lambda_i\). Define the explicit \(4\times4\) integer matrix \(U\) by
\begin{align}
 U_{kt}={}&\bigl((w_t+a_k)^2-5b_k^2\bigr)^2(25+w_t)^{44}
                -(1+w_t)^{48} \notag\\
 &{}-24(B_0p)_t-\ell_k\sum_{i,h} A_{ih}(B_0)_{th},
 \qquad (w_t)_t=(0,2,4,24).                                \label{resid}
\end{align}
We seek \(C\in\Z_{\ge0}^{8\times5}\) with \(K_0CB_0^{\mathsf T}=U\). A rational point deep in the positive cone leaves room for a small signed correction after flooring. Here is a compact exact encoding of every coefficient. It specifies a way to reproduce the proof without a large integer table.

\begin{enumerate}
\item Start with \(Y\) the \(8\times5\) matrix all of whose entries are \(10^{30}\). For each row of \(U-K_0YB_0^{\mathsf T}\), apply \(d\). Collect the resulting rows into the \(4\times4\) matrix \(V\).
\item For \(h=0,1,2\) put \(J_h=(0,1,2,3)\), and put \(J_3=(0,2,5,6)\). Add \(K_0[:,J_h]^{-1}V[:,h]\) to the four entries \(Y[J_h,h]\). The notation selects the indicated columns or rows in their displayed order. These nonsingular four-dimensional solves give nonnegative rational increments. They give \(K_0YB_0^{\mathsf T}=U\) because \(d\) gives exact coefficients on the first four columns of \(B_0\).
\item Floor each entry of \(Y\) and add the integer matrix
\[
 Z=\begin{pmatrix}
 26&0&-136&58&153\\0&0&0&0&0\\-138&0&728&-310&-818\\
 8&0&-48&20&53\\-125&0&663&-283&-744\\125&0&-663&283&744\\
 0&0&0&0&0\\105&0&-551&236&620
 \end{pmatrix}.
\]
\end{enumerate}
For an arithmetic check, both \(U-K_0\lfloor Y\rfloor B_0^{\mathsf T}\) and \(K_0 Z B_0^{\mathsf T}\) equal
\[
 \begin{pmatrix}
 12600&161400&45720&21724920\\100&100&820&74020\\
 0&160&0&350400\\0&2040&240&246240
 \end{pmatrix}.
\]
The smallest entry of \(C=\lfloor Y\rfloor+Z\) is \(10^{30}-818\). Thus this procedure does not divide a permutation module. The two small Smith decompositions, with invariant factors \(20,20,600,15000\) and \(1,2,4,1320\), respectively, were used to find \(Z\). For verification, multiplication suffices.

\begin{prop}\label{perm}
As characters of \(A\times B\),
\begin{equation}
 f_{44}=(1+w)^{48}+(r-1)P+
        \sum_{i=0}^4\sum_{h=0}^4A_{ih}\lambda_iQ_h+
        \sum_{j=0}^7\sum_{h=0}^4C_{jh}\pi_jQ_h .              \label{decomp}
\end{equation}
All elementwise multiplicities are nonnegative integers.
\end{prop}
\begin{proof}
Outside \(K\) the kernel terms vanish and the residue repair gives \eqref{decomp}. On \(K\), \eqref{resid} and the correction give the remaining term. The finite calculations can also be checked without using the organization by rational types. Enumerate determinant-one matrices as above and close each subgroup generator list under multiplication (for \(H_j\), enumerate the displayed subspace instead). For each conjugacy class compute \eqref{marks} using its actual size and intersection, not an average within a type. Compute the left side by \eqref{unit}--\eqref{nonunit} and by counting fixed vectors. This checks \(49\cdot15=735\) class pairs in groups of orders 15000 and 1320, using all 18 subgroup entries. At the identity \((w,a,b,r)=(24,25,0,25)\), so the dimension is \(49^{48}\). The two natural sets, 20 nonzero cyclic products and 40 kernel products in \eqref{decomp} give 62 summand families, not 62 transitive orbits.
\end{proof}

Figure~\ref{fig:counts} shows where the nonzero product multiplicities occur in \eqref{decomp}, including the zeros in the cyclic part.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/multiplicities.pdf}
\caption{\textbf{Product terms in the integral certificate.} A cell in row \(Q_h\) and column \(L_i\) or \(H_j\) records the number of decimal digits in \(A_{ih}\) or \(C_{jh}\), not the coefficient itself. Thus 20 cyclic and 40 kernel products occur. With the two natural sets, their characters agree with \(f_{44}\) on all \(49\times15\) class pairs, with dimension \(49^{48}\) at the identity.}
\label{fig:counts}
\end{figure}

Equality of complex characters for a finite group gives an invertible intertwiner \(T\). As both actions are unitary, \(T(T^*T)^{-1/2}\) is a unitary intertwiner. Transport the orthonormal point basis to obtain a single basis for all torus operators. For every \(n>44\), tensor with \(V_0^{\otimes(n-44)}\), itself a permutation representation. This proves the positive side of Theorem~\ref{main}.

\subsection{The six-cycle obstruction below threshold}

The integral matrix \(\left(\begin{smallmatrix}0&1\\-1&4\end{smallmatrix}\right)\in\SL(\mathbb Z)\) reduces to the pair
\[
 g=\begin{pmatrix}0&1\\24&4\end{pmatrix}\!\!\pmod {25},\qquad
 h=\begin{pmatrix}0&1\\10&4\end{pmatrix}\!\!\pmod {11}.
\]
At the indicated powers one obtains by \eqref{unit}--\eqref{nonunit}
\[
\begin{array}{c|rrrr}
 e&1&2&3&6\\ \hline
 \chi_{V_0}((g,h)^e)&1&5&25&29\\
 \chi_{V_1^{\otimes2}\otimes V_2^{\otimes2}}((g,h)^e)&1&625&625&1
\end{array}.
\]
If \(f_n\) were an actual permutation character, the number of six-cycles of this element would be
\[
  c_6(n)=\frac{29^n-625\,25^n-625\,5^n+1}{6}.                     \label{neg}\tag{*}
\]
It is negative for \(0\le n\le43\), since \(29^{43}<625\,25^{43}\) and \(29/25>1\). At \(44\) it is positive. Positivity of this single expression would not give a basis. Proposition~\ref{perm} does. In particular the seven-layer case \(n=3\) should not be mistaken for an example that passes every torus-word test.

\paragraph{A useful comparison of screens.}
There are several weaker routes to a positive character. For example, let \(P_{25}\) permute all vectors modulo 25 and \(X_{25}\) permute the primitive ones modulo the five scalars \(1+5j\). Here both are \(A\)-sets. With \(r\) as before, their characters satisfy
\[
 R_1^2=R_2^2=P_{25},\quad
 2(R_1+R_2)=X_{25}-r+5,\quad
 200R_1R_2=625-900r+450P_{25}+60r^2-36rP_{25}+P_{25}^2 .
\]
These are character identities, with powers denoting tensor powers. They can be verified on the same 49 classes. Count the fixed vectors directly, and for \(X_{25}\) count the primitive \(v\) satisfying \(gv=(1+5j)v\) for some \(j\) and divide by five. In particular the direct sum of the five \(V_u\) is the permutation module of \(X_{25}\sqcup5\{*\}\sqcup5W\), since \(R_1\simeq R_4\) and \(R_2\simeq R_3\). This is \emph{not} the example in Theorem~\ref{main}. It adds branches, including the untwisted one. Likewise, multiplying a character to clear denominators or tensoring with another double establishes a statement about a different representation. Neither operation licenses cancellation in the semiring of finite sets. The correction in \eqref{decomp} avoids all three changes.

\section{Surgery distinguishes the stack from its reverse}\label{surg}

Let \(M\) be \(+5\) integral surgery on the figure-eight knot, with the orientation convention of Sheffer’s surgery formula \cite[Prop.~3.1, Eqs.~(6)--(7), App.~B]{sheffer}. Each untwisted layer multiplies the surgery value by \(53/11>0\), so its nonreality persists on both sides of the torus threshold. With \(\zeta=\exp(2\pi i/5)\), we write the known one-factor values in cyclotomic form:
\begin{equation}
 z_u=Z_{\V_u}(M)=(1+22\zeta^u+242\zeta^{-u})/55.             \label{zu}
\end{equation}
The colored knot formula of Bonderson et al.\ \cite[Thm.~4.5]{bonderson} and the surgery normalization in \cite[Eq.~(6) and App.~B]{sheffer} give the following direct check. The zero-writhe diagram on a \(b^k\)-flux has color count equal to the number of \(x,y\in\F_{11}\) satisfying
\[
 (1-3\cdot 3^k+3^{2k})(x-y)=0.
\]
This is \(11,121,121,11\) for \(k=1,2,3,4\). Each \(b^k\)-flux contribution after summing its electric labels is this count times \(\zeta^{u k^2}/55\). The pure charges give \(1/55\) and the nontrivial \(a\)-flux terms cancel in the sum over the eleven electric characters, since \(11\nmid5\). This proves \eqref{zu} from the surgery formula, without choosing signs of square-root approximations.

Partition functions multiply under stacking and conjugate under reversal of a unitary theory. Here \(z_0=53/11>0\). Using \(1+\zeta+\cdots+\zeta^4=0\), the coefficients of
\(55^4(z_1^2z_2^2-\overline{z_1^2z_2^2})\) on \(1,\zeta,\zeta^2,\zeta^3\) are
\[
 (-2787375800,\,-5574751600,\,-3407980400,\,-2166771200).
\]
Thus \(Z_{\D_n}(M)=z_1^2z_2^2(53/11)^n\) is nonreal at every \(n\), even though a center has trivial multiplicative central charge (\(c_-=0\bmod 8\)). Local obstructions to removing complex phases at zero chiral central charge have also been exhibited for stabilizer states \cite{ellison}. The extra property here is the common permutation basis. The comparison stack \(\V_1\V_4\V_2\V_3\V_0^n\) has equivalent modular data by the square-class coincidences of \cite[Cor.~4.2]{ms}. Here reversal replaces \(u\) by \(-u\). In the unitary finite-gauge theory, reversing orientation conjugates the cocycle weights and hence the twist class. Thus the two conjugate pairs can be interchanged, and the untwisted factors are self-reverse. This proves reversibility of the comparison, not merely equality of its modular data. We do \emph{not} know from this construction that it admits a stoquastic representative.

For comparison consider the unnormalized weighted Gauss sums
\(\tau_m=\sum_x d_x^2\theta_x^m\), over simple objects of quantum dimension \(d_x\) and twist \(\theta_x\). For one \(\V_u\), put \(s=11\) if \(11\mid m\), else \(s=1\). The three cases are
\[
 \tau_m(\V_u)=
 \begin{cases}
 55s,&5\nmid m,\\
 55(s+44),&5\mid m,\quad u=0\ \text{or}\ 25\mid m,\\
 55(s-11)+605\bigl(\frac{(m/5)u}{5}\bigr)\sqrt5,&
                 5\mid m,\quad u\ne0,\quad 25\nmid m .
 \end{cases}
\]
Indeed the charge and \(a\)-flux sectors together give \(55s\). For each \(b^k\), \(1\le k\le4\), the five charges sum to zero unless \(5\mid m\), in which case their combined weighted contribution is \(605\,\zeta^{(m/5)u k^2}\). The parentheses in the last line denote the Legendre symbol modulo 5. The sum of \(\zeta^{(m/5)u k^2}\) over nonzero \(k\) is that symbol times \(\sqrt5\), minus 1. Multiplication over the stack yields
\(\tau_m(\V_1)^2\tau_m(\V_2)^2\tau_m(\V_0)^n>0\). The two twisted sums are conjugates in \(\mathbb Q(\sqrt5)\) in the last case and neither vanishes. There are 275 residues to check, including non-coprime powers and zero. This completes the proof of Theorem~\ref{main}. Berean-Dutcher et al.\ \cite[pp.~18--19]{atlas} already give non-Abelian examples, including a twisted quaternion-group double, with real higher Gauss sums but no time-reversal relabeling of modular data. Their reality test is distinct from strict positivity and does not give the common orthonormal permutation basis. All statements so far concern categories or their finite-dimensional representations. The Hamiltonian implication below requires additional reasoning.

\section{Selecting a positive clustering component}\label{phase}

In a fixed on-site product basis call a state \emph{positive in entries} if every finite reduced matrix has real nonnegative entries. A mixture can have this property without all its components having it. The goal is to select a single member of a \emph{supplied} ensemble, not a new decomposition of the same matrix. This differs from a finite de Finetti approximation tested with nonnegative effects \cite{gj}. For finite ensembles the abstract moment step is also an application of the common Perron theorem for commuting cone-preserving operators \cite[Prop.~3.2]{huzhong}; the state-specific reduction supplies the distant probes and anchor inequalities. The distinction matters for a real Hamiltonian which can exchange two branches by complex conjugation.

\begin{lemma}[Moments with anchors]\label{anchor}
Let \(\mu\) be a probability on a compact metrizable space \(X\). A countable set of continuous functions \(f_j:X\to\C\), closed under conjugation, separates points. Suppose \(\int F\,d\mu\in[0,\infty)\) for every monomial \(F\) in the \(f_j\), allowing repetitions and \(1\). There is an \(x_*\in\operatorname{supp}\mu\) with \(f_j(x_*)\in[0,\infty)\) for every \(j\). The same point satisfies \(a(x_*)\in[0,\infty)\) for every continuous \(a\) such that \(\int aF\,d\mu\in[0,\infty)\) for all these monomials.
\end{lemma}
\begin{proof}
At each step, write \(\mu\) for the current probability and put \(\rho=\max_{\operatorname{supp}\mu}|f|\) for the next coordinate \(f\). If \(\rho=0\), do nothing. Otherwise multiply the measure by \(|f|^{2m}\) and renormalize. This preserves every moment and anchor inequality, because the multiplier is a permitted monomial and the normalization is positive. Any weak limit as \(m\) tends to infinity is supported on \(|f|=\rho\). A neighborhood where \(|f|\) is closer to its maximum dominates the mass on any smaller closed sublevel set. On that shell set \(v=f/\rho\). Tilt the measure once more, now by
\[
 \frac{1-t^2}{\abs{1-tv}^2}
   =1+\sum_{k\ge1}t^k(v^k+\bar v^k),\qquad 0<t<1 .
\]
This is pointwise nonnegative and its absolutely convergent expansion preserves all the inequalities. Its normalization is at least one. Off any neighborhood of \(v=1\) the multiplier tends uniformly to zero as \(t\uparrow1\). Any limiting probability is therefore supported on \(f=\rho\ge0\). Continuity preserves the inequalities through both weak limits. Repeat for each coordinate. The resulting supports are nested nonempty compact sets, each later one retaining earlier fixed values. Their intersection is a point because the functions separate points. The measures converge weakly to its unit mass and the anchor inequalities with empty word give the last assertion.
\end{proof}

Consider the quasi-local algebra \(\calA\) on \(\Z^d\) with the same finite-dimensional spin algebra at every site (a finite unit cell may be blocked). We need translations of each finite ball to have a fixed matrix-unit basis and dimension. The component states need not be translation invariant. Matrix units of each finite local algebra include their adjoints. For a finite family \(\sigma_a\) with weights \(p_a>0,\ \sum_a p_a=1\), assume \emph{uniform finite-order clustering}. For every fixed number of norm-one probes of uniformly bounded support diameter, the error in factorizing a product into its expectations tends to zero as their minimum mutual distance tends to infinity, uniformly in their locations and in the component. Write \(a\sim b\) when for every fixed radius \(R\)
\[
  \lim_{\abs{x}\to\infty}
   \bigl\|(\sigma_a-\sigma_b)|_{\calA_{B_R(x)}}\bigr\|=0.
\]
The norm is the dual norm on the local algebra. Two inequivalent components have a positive fixed-radius distinguishability limsup along some sequence to infinity.

\begin{theorem}[Conditional component selection]\label{finite}
If \(\Omega=\sum_a p_a\sigma_a\) is positive in entries, then for some equivalence class \(C\) the state
\[
    \sigma_C=\frac{\sum_{a\in C}p_a\sigma_a}{\sum_{a\in C}p_a}
\]
is positive in entries everywhere. If all pairs are inequivalent, a single actual component is positive.
\end{theorem}
\begin{proof}
For a translated local matrix unit take subsequential limits, at infinity, of the vector of its component expectations. Each limit vector is constant on every equivalence class. Conversely, if the local dual norm for a pair has positive limsup at some radius, write each norm-one distinguishing observable in the matrix units of that ball. Its coefficients have modulus at most one, so some entry separates the pair by at least the norm gap divided by the number of matrix units (up to any error in attaining the norm). One entry recurs along a subsequence because the ball is a fixed translate type. Passing to a further subsequence gives a vector separating the pair. Choose finitely many such vectors \(f_j\) separating all classes, and their conjugates. Every vector can be approximated by its realizing probes at arbitrarily distant positions.

For any finite word in these vectors choose realizing sequences for its factors, with all probes tending apart and to infinity. This is possible even for repeated vectors, by successive choices at each required tolerance and distance. The product of the disjoint matrix units has nonnegative entries. Its expectation in \(\Omega\) is therefore real nonnegative. Cluster factorization in each component gives in the limit the mixed moment of the \(f_j\) over the finite space of classes, weighted by \(\sum_{a\in C}p_a\). With any fixed matrix unit \(E\) held at an arbitrary anchor, repeat the argument far from its support. The additional coordinate in the limiting moment is \(C\mapsto\sigma_C(E)\). The relative weights inside the class were unaltered. Lemma~\ref{anchor} selects one class on which every such anchor is real nonnegative. This proves the assertion on every finite region.
\end{proof}

The hypothesis at infinity cannot be reduced to distinctness at infinitely many sites. On \(\Z\) take two product states with local vectors
\((|0\rangle+e^{\pm i\theta_x}|1\rangle)/\sqrt2\), where \(\theta_x=(\pi/9)2^{-|x|}\). They are clustering and differ at every site, yet fall in the same class. For binary strings \(b,c\) on a finite \(\Lambda\), their equal mixture has matrix entry
\[
 2^{-|\Lambda|}\cos\!\left(\sum_{x\in\Lambda}(b_x-c_x)\theta_x\right)>0
\]
since \(\sum_x\theta_x=\pi/3\). Neither product state is real. This explains why selecting the conditional mixture rather than an arbitrarily chosen branch is necessary.

\begin{cor}[Uniformly local changes of basis]\label{local}
Suppose an automorphism \(\alpha\) of \(\calA\) and its inverse have uniform quasi-local tails in the following sense. Images of the unit ball of an algebra on any fixed shape are approximable on radius-\(R\) enlargements with norm error tending to zero uniformly over all translations. Then such changes preserve the preceding clustering and the equivalence relation for finite families. In particular Theorem~\ref{finite} applies to the transformed states \(\sigma_a\circ\alpha\).
\end{cor}
\begin{proof}
Truncate the image of each of a fixed number of local probes with uniform tail error. For fixed truncation radius the clustering hypothesis applies as separations grow. Sending the tail bound to zero proves clustering for the transformed states. The same truncation gives the implication \(a\sim b\Rightarrow a'\sim b'\) for the transformed family by testing the dual norm on a bounded enlargement. Applying this implication to \(\alpha^{-1}\) proves the converse.
\end{proof}

There is an alternative that allows infinitely many \emph{homogeneous} states. Suppose \(X\) is a compact metrizable family of translation-invariant states in the weak-* topology, each clustering for separated products of every fixed finite collection of local observables, and \(\mu\) a probability on \(X\). If \(\int(\omega\circ\alpha)\,d\mu\) is positive in entries under the assumptions of Corollary~\ref{local}, then \(\omega_*\circ\alpha\) is positive in entries for some \(\omega_*\in\operatorname{supp}\mu\). Finite-period families may first be blocked with a common period.

To prove this, translate \(\alpha\) and \(\alpha^{-1}\) about widely separated centers \(x_m\). Uniform tails and finite-dimensional local algebras give norm precompactness on each fixed local matrix unit. A joint diagonal subsequence of \(\tau_{-x_m}\alpha\tau_{x_m}\) and its inverses converges in pointwise norm, first on local operators and then by isometry on all of \(\calA\). The limits \(\beta,\gamma\) are inverse automorphisms. Insert the fixed operator \(\gamma(A)\) before passing to the limit in the compositions and use the isometry bound, and do the same in reverse. Thus \(f_E(\omega)=\omega(\beta(E))\) separates points. Homogeneity identifies the expectations of the original distant translated probes with these coordinates in the limit. For each fixed word, truncate the images in norm, space out the translated probes, use clustering in each component, then let the tail error go to zero. Bounded convergence gives all mixed moments. Keeping a fixed matrix unit \(D\) yields the anchor \(a_D(\omega)=\omega(\alpha(D))\). Lemma~\ref{anchor} proves the claim. Compactness is imposed on a family of clustering states, not just on its potentially nonclustering weak closure. There is no corresponding assertion here for infinite disordered ensembles.

\paragraph{Moment order for one repeated probe.}
A related finite bound shows why fixed low-order tests are unreliable here. For a finite ensemble of probe values, divide by their maximum nonzero modulus and merge equal normalized values \(u_a\) with probabilities \(p_a\). Assume none is 1 and write \(v_n=\sum_a p_a u_a^n\), \(s=\sum_{|u_a|=1}p_a^2>0\). Put
\[
 C_1=\sum_a\frac{p_a}{|1-u_a|},\qquad
 C_2=\sum_{u_a\bar u_b\ne1}\frac{p_ap_b}{|1-u_a\bar u_b|}.
\]
The finite geometric sum on the unit disk gives \(N^{-1}\sum_{n=1}^N\Re v_n\le2C_1/N\) and \(N^{-1}\sum_{n=1}^N|v_n|^2\ge s-2C_2/N\). If every \(v_n\) were real nonnegative, then \(|v_n|^2\le v_n\). Hence one of the first \(N\) moments fails positivity whenever \(N>2(C_1+C_2)/s\). The bound depends on the ensemble. For a limiting moment \(v_n\notin[0,\infty)\), the corresponding finite-probe moment also lies outside that ray once the clustering error is smaller than \(\operatorname{dist}(v_n,[0,\infty))\). For a negative real moment this distance is \(\lvert v_n\rvert\).

\paragraph{A finite witness at fixed resources.}
For a compact class of basis maps in the pointwise-norm topology and a fixed mixture, suppose no map makes the mixture positive in entries. Then some finite region and some \(\eta>0\) witness failure for \emph{every} map in that class. Its reduced density matrix has trace-norm distance at least \(\eta\) from every matrix in the set of positive-in-entries density matrices there. Indeed every map has an offending matrix entry on a finite region. Its distance from the nonnegative real ray persists in an open neighborhood by continuity. Take a finite subcover, the union of its finitely many regions and the minimum of the positive margins. Partial trace preserves entrywise positivity, and testing a local matrix unit of norm one bounds trace-norm distance from below. Fixed-depth, fixed-range circuits have compact closure with uniform inverse control, by diagonal extraction of local gate patterns and gates on fixed finite-dimensional spaces. The conclusion is existential, not an efficient witness or a margin uniform in depth.

\section{The scoped local Hamiltonian obstruction}\label{ham}

Use the positive semidefinite local commuting-projector realization
\(H_{\D}=\sum_Xh_X\) of the twisted doubles and their stack \cite{hww}, on connected periodic lattices. Denote its size-independent gap by \(\Delta>0\). The torus ground multiplet within one bulk order has the same local planar limit, a clustering bulk state \(\omega_{\D}\). This is the usual bulk local-indistinguishability input for the fixed-point realization. We use its ground-band limit, not a classification of all possible interface states on the plane.

The real simulation using aligned \(Y\)-control ancillas and conjugate uniform sectors is standard \cite[Lem.~22, Eqs.~(107)--(112)]{cmp}. Here positivity of each local term with a single nearby control gives the elementary size-independent domain-wall gap below. Give a lattice of control qubits the same finite-cell periodicity, choose a nearby control site \(c(X)\) for each local term, and decompose \(h_X=A_X+iB_X\) with \(A_X\) real symmetric and \(B_X\) real antisymmetric. With Pauli matrix \(Y\), take
\begin{equation}
 H_{\rm r}=J\sum_{\langle ij\rangle}\frac{1-Y_iY_j}{2}
      +\sum_X\bigl(A_X\otimes I+B_X\otimes iY_{c(X)}\bigr),
       \qquad J>0.                                            \label{Hr}
\end{equation}
The matrix of each term in \eqref{Hr} is real symmetric. Every \(Y_i\) commutes with the full Hamiltonian. In a given control sector the system terms are \(h_X\) or \(\overline{h_X}\) and are positive semidefinite, even if they do not commute across a domain wall. A nonuniform configuration on the connected lattice costs at least \(J\). The two uniform sectors reproduce \(H_\D\) and \(\overline{H_\D}\), respectively, with identical spectra and ground energy zero. Thus the gap is at least \(\min(J,\Delta)\), and at \(n=44\) the torus ground band has rank \(2\cdot49^{48}\). The normalized projector is block diagonal with weight one half on each uniform sector because their ranks agree. By the stated planar-limit input it converges locally to the equal mixture of two clustering branches. Their expectations of \(Y\) are opposite at every control site. Their orders are \(\D_{44}\) and its reverse. The modular theorem concerned a \emph{single} one of these orders. It did not use direct-sum multiplicity from the realification.

\begin{cor}\label{phys}
For the two-branch model \eqref{Hr}, consider basis changes as in Corollary~\ref{local} which preserve the identification of the intrinsic topological order of each branch. Use the usual symmetry action on that identification. An on-site antiunitary fixing a branch conjugates its unitary ribbon theory, hence requires equivalence with its reverse. No such basis makes the ground-band mixture positive in entries. In particular, a locally stoquastic representative with this transported mixture as the local limit of its finite-volume Gibbs states along some inverse-temperature sequence is excluded.
\end{cor}
\begin{proof}
The transformed branches remain clustering and inequivalent at infinity by Corollary~\ref{local}. If their mixture were positive in entries, Theorem~\ref{finite} would select an actual positive branch. Product-basis complex conjugation fixes every finite reduced state of that branch. Under the stated antiunitary identification it would be reversible. Section~\ref{surg} excludes reversibility for either branch. For the Hamiltonian statement, a stoquastic matrix is real with nonpositive off-diagonals. After adding a suitable scalar to its negative, the exponential series is entrywise nonnegative, so its Gibbs states and their local limits are positive in entries.
\end{proof}

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/scope.pdf}
\caption{\textbf{Two different uses of positivity (schematic).} On the left, a decomposition into permutation characters with nonnegative integer coefficients gives an abstract torus basis for one order. On the right, positivity of the transported mixture would fix a branch under product-basis conjugation. Only with the locality and antiunitary identification hypotheses of Corollary~\ref{phys} does this contradict the surgery invariant. The torus character neither establishes nor rules out a local implementation of its permutation basis.}
\label{fig:scope}
\end{figure}

For an exactly degenerate ground band, the zero-temperature Gibbs limit is its normalized projector. More generally, denote finite-volume dimension by \(d_L\) and suppose the transported band has rank \(D\), energies in \([E_0,E_0+\epsilon_L]\), and complement at energies at least \(E_0+\Delta_L\). For its projector \(P_L\) and Gibbs state \(\rho_{\beta,L}\), separating the in-band weight from its complement gives
\[
 \|\rho_{\beta,L}-P_L/D\|_1
 \le e^{\beta\epsilon_L}-1+
       2(d_L/D)e^{-\beta(\Delta_L-\epsilon_L)} .
\]
Indeed the relative in-band Gibbs weights lie between \(e^{-\beta\epsilon_L}\) and \(e^{\beta\epsilon_L}\) times \(1/D\). The complementary Gibbs mass is bounded by the last term without its factor 2. Thus it suffices that \(\beta_L\epsilon_L\to0\) and \(\beta_L\Delta_L-\log d_L\to+\infty\). For a path version we require the hypotheses of the isolated-band spectral flow \cite[Thms.~5.2 and 5.5]{bmns}, namely smooth local interactions with uniform decay and derivative bounds, uniform separation of the selected band, controlled thermodynamic limit giving the quasi-local automorphism and inverse, and transport of the selected ground-band limit. The cited flow transports a set of states. Its mere existence does not identify the particular equal-weight limit. At a split-band endpoint the above Gibbs approximation or an equivalent positivity argument is needed. A gap alone has not established these requirements.

The real two-branch construction is useful because it permits spontaneous interchange by conjugation. An invariant mixture alone would not exclude that possibility, as the sign-obstruction literature already emphasizes \cite{ringel,sgr}. Sheffer \cite[Secs.~2.1--2.2, 3.1]{sheffer} already gives a conditional single-branch wavefunction diagnostic: a nonreal surgery value, when its phase is extracted by replica-permutation overlaps, is incompatible with nonnegative wavefunction entries. The obstruction here uses an actual invariant component of the supplied mixture. It does not construct lattice implementations of the abstract torus permutations. Nor does it preclude representations which do not make the local density matrices positive. In particular the sign-free stochastic series expansions for twisted doubles in \cite{shackleton} address a different notion. We have not compared two categories of identical modular data with one proved stoquastic. Higher genus, punctures, and an implication from an arbitrary microscopic gap to the assumed branch structure remain outside these results.

\Needspace{8\baselineskip}\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begingroup\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{1.5pt plus .5pt minus .5pt}
\bibitem{ms} M. Mignard and P. Schauenburg, \emph{Modular categories are not determined by their modular data}, \arxiv{1708.02796}.
\bibitem{sgr} A. Smith, O. Golan and Z. Ringel, \emph{Intrinsic sign problems in topological quantum field theories}, Phys. Rev. Research \textbf{2} (2020), 033515. \arxiv{2005.05343}.
\bibitem{seo} D. Seo, M. You, H.-C. Kim and G. Y. Cho, \emph{Most two-dimensional bosonic topological orders forbid sign-problem-free quantum Monte Carlo: Nonpositive Gauss sum as an indicator}, \arxiv{2503.21925v2}.
\bibitem{fq} D. S. Freed and F. Quinn, \emph{Chern--Simons theory with finite gauge group}, Comm. Math. Phys. \textbf{156} (1993), 435--472. \arxiv{hep-th/9111004}.
\bibitem{hww} Y. Hu, Y. Wan and Y.-S. Wu, \emph{Twisted quantum double model of topological phases in two dimensions}, Phys. Rev. B \textbf{87} (2013), 125114. \arxiv{1211.3695}.
\bibitem{stromberg} F. Str\"omberg, \emph{Weil representations associated to finite quadratic modules}, \arxiv{1108.0202}.
\bibitem{bartel} A. Bartel and T. Dokchitser, \emph{Brauer relations in finite groups}, J. Eur. Math. Soc. \textbf{17} (2015), 2473--2512. \href{https://doi.org/10.4171/JEMS/563}{doi:10.4171/JEMS/563}.
\bibitem{sheffer} Y. Sheffer, \emph{Universal entanglement probes of topological order and locally-achiral manifolds}, \arxiv{2606.18361v2}, especially App.~B.
\bibitem{bonderson} P. Bonderson, C. Delaney, C. Galindo, E. C. Rowell, A. Tran and Z. Wang, \emph{On invariants of modular categories beyond modular data}, \arxiv{1805.05736}.
\bibitem{bmns} S. Bachmann, S. Michalakis, B. Nachtergaele and R. Sims, \emph{Automorphic equivalence within gapped phases of quantum lattice systems}, \arxiv{1102.0842}.
\bibitem{ringel} Z. Ringel and D. L. Kovrizhin, \emph{Quantized gravitational responses and the sign problem}, \arxiv{1704.03880}.
\bibitem{gsr} O. Golan, A. Smith and Z. Ringel, \emph{Intrinsic sign problem in fermionic and bosonic chiral topological matter}, \arxiv{2005.05566}.
\bibitem{gj} W. Gay and F. G. Jeronimo, \emph{The collapse of unentangled stoquastic Merlin--Arthur proof systems}, \arxiv{2605.16249}.
\bibitem{ellison} T. D. Ellison, D. Lee, Z. Li, A. Moharramipour, Y. Panahi and B. Yoshida, \emph{Many-body chirality of topological stabilizer states}, \arxiv{2606.20472}.
\bibitem{shackleton} L. Shackleton, \emph{Twisted quantum doubles are sign problem-free}, Phys. Rev. Lett. \textbf{136} (2026), 186503. \arxiv{2509.03708}.
\bibitem{gustafson} P. Gustafson, \emph{Finiteness for mapping class group representations from twisted Dijkgraaf--Witten theory}, \arxiv{1610.06069}.
\bibitem{cgr} A. Coste, T. Gannon and P. Ruelle, \emph{Finite group modular data}, \arxiv{hep-th/0001158}.
\bibitem{cmp} T. S. Cubitt, A. Montanaro and S. Piddock, \emph{Universal quantum Hamiltonians}, \arxiv{1701.05182}.
\bibitem{atlas} Berean-Dutcher et al., \emph{Learning the Anyon Atlas}, \arxiv{2611.24752}.
\bibitem{huzhong} Hu and Zhong, \href{https://doi.org/10.1017/fms.2024.158}{doi:10.1017/fms.2024.158}, Prop.~3.2.
\end{thebibliography}\endgroup
\end{document}